\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,geometry,graphicx,booktabs,xcolor,fancyhdr,needspace}
\usepackage[unicode,colorlinks]{hyperref}
\definecolor{blue}{HTML}{183750}
\definecolor{teal}{HTML}{006656}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdftitle={Exact asymptotic ranks of two seven-vertex graph tensors},
 pdfauthor={Klim Rumiantsev},pdfsubject={G7.763 and G7.764},
 pdfkeywords={asymptotic rank, graph tensors, spectral geometry, Lean 4}}
\newsavebox{\eqbox}
\newcommand{\showeq}[1]{\sbox{\eqbox}{$\displaystyle #1$}%
\[\ifdim\wd\eqbox>\linewidth\typeout{Wide formula \the\inputlineno, \the\wd\eqbox}\resizebox{\linewidth}{!}{\usebox{\eqbox}}\else\usebox{\eqbox}\fi\]}
\newcommand{\sect}[1]{\Needspace{6\baselineskip}\section{\texorpdfstring{\color{blue}#1}{#1}}}
\newcommand{\parthead}[1]{\Needspace{4\baselineskip}\subsection*{\color{teal}#1}}
\newcommand{\Rank}{\widetilde R_k}
\newcommand{\vertex}[3]{\put(#1,#2){\makebox(0,0){\color{blue}\setlength{\fboxsep}{2.2pt}\fcolorbox{blue}{white}{\makebox[8pt]{\small$\strut #3$}}}}}
\newcommand{\wire}[4]{\put(#1,#2){\rotatebox[origin=l]{#3}{\rule{#4pt}{0.7pt}}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\small\color{teal}PREPRINT \quad $\cdot$ \quad 19 DECEMBER 2026\par}
\vspace{9pt}
{\LARGE\bfseries\color{blue}Exact asymptotic ranks of two\\[4pt]seven-vertex graph tensors\par}
\vspace{9pt}
{\large Klim Rumiantsev\par}
\href{mailto:klim.i.rumyantsev@gmail.com}{\small\texttt{klim.i.rumyantsev@gmail.com}}
\end{center}
\begin{abstract}
\noindent
We determine the asymptotic ranks of the graph tensors of
\(\overline{K_2}\vee(K_3\sqcup K_2)\) and \(K_2\vee(K_3\sqcup K_2)\)
over every field. For wire dimension \(n\ge2\) both ranks equal \(n^{81/8}\).
These graphs are G7.763 and G7.764 in Tomar's seven-vertex census.
The three-block lower bound is sharp even though Tomar's CAT(0) relaxation
exceeds it. To prove the upper bound we use the price of a shared binary
label to constrain two directions in a tangent cone. A comparison argument
on expanding balls then bounds distances from two centers to a common point
on a segment. We combine these bounds with nonuniform mass inequalities
and finite certificates in rational arithmetic. A Lean 4 formalization
proves the rank formulas, including the tensor-theoretic inputs and the
finite verification.
\end{abstract}
\sect{The two graphs and the spectral reduction}
Let \(A\) span a triangle, let \(B\) span a disjoint edge, and join both
vertices of a third set \(H=\{H_1,H_2\}\) to all five vertices of \(A\cup B\).
We call the vertices of \(H\) the poles. Write \(G_-\) for this graph
and \(G_+\) for the graph obtained by joining the poles.
Thus \(G_-=\overline{K_2}\vee(K_3\sqcup K_2)\) and
\(G_+=K_2\vee(K_3\sqcup K_2)\), where \(\vee\) denotes the graph join.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(282,110)
\color{blue!60}
\wire{35}{55}{19.9831}{117.0470}
\wire{145}{95}{-38.1076}{64.8151}
\wire{89}{95}{0.0000}{56.0000}
\wire{145}{95}{-21.2237}{110.4943}
\wire{89}{15}{55.0080}{97.6524}
\wire{35}{55}{-19.9831}{117.0470}
\wire{145}{15}{38.1076}{64.8151}
\wire{89}{95}{-55.0080}{97.6524}
\wire{145}{15}{21.2237}{110.4943}
\wire{89}{15}{0.0000}{56.0000}
\color{blue}
\wire{35}{55}{36.5289}{67.2012}
\wire{35}{55}{-36.5289}{67.2012}
\wire{89}{15}{90.0000}{80.0000}
\wire{196}{55}{0.0000}{52.0000}
\color{teal}
\multiput(145,25)(0,8){8}{\rule{1.3pt}{4pt}}
\vertex{35}{55}{0}\vertex{89}{95}{2}\vertex{89}{15}{4}
\vertex{196}{55}{1}\vertex{248}{55}{3}
\vertex{145}{95}{5}\vertex{145}{15}{6}
\put(10,55){\makebox(0,0){\color{teal}$A$}}
\put(273,55){\makebox(0,0){\color{teal}$B$}}
\end{picture}\par
{\small\textbf{Figure 1.} Census labels. The dashed edge belongs only to \(G_+\).}
\end{center}
\noindent\textbf{Theorem 1.} \emph{For every field \(k\) and integer \(n\ge2\),}
\[
 \boxed{\quad\Rank(T(G_-,n))=\Rank(T(G_+,n))=n^{81/8}.\quad}
\]
\noindent Here \(T(G,n)\) is the tensor formed by placing an identity matrix
of size \(n\) on every edge and grouping the incident indices at each vertex.
The exponent of each graph is \(81/8\). The proof requires one upper bound,
for \(G_+\), and one lower bound, for \(G_-\). Deleting the pole edge is a
local restriction.

\parthead{Rank, the census and the obstruction}
For \(G=(V,E)\), choose an order on the edges incident with each vertex
and write \([n]=\{1,\ldots,n\}\). Explicitly,
\[
 T(G,n)=\sum_{\lambda:E\to[n]}\bigotimes_{v\in V}
       e_{\lambda|_{E(v)}}\ \in\ \bigotimes_{v\in V} k^{[n]^{E(v)}}.
\]
Write \(R_k\) for the least number of simple tensors in a decomposition.
Products of tensors group the factors belonging to the same party. By
submultiplicativity the following limit exists for nonzero tensors,
\[
 \Rank(T)=\lim_{m\to\infty}R_k(T^{\otimes m})^{1/m},\qquad
 \tau_k(G)=\log_2\Rank(T(G,2)).
\]
Pairing wire indices identifies the product at sizes \(n_1,n_2\) with
the tensor at size \(n_1n_2\). Restricting to smaller wire dimensions
is a local projection. Sandwiching \(n^m\) between powers of two with
exponents \(\lfloor m\log_2 n\rfloor\) and \(\lceil m\log_2 n\rceil\)
and taking \(m\)-th roots gives \(\Rank(T(G,n))=n^{\tau_k(G)}\).

The graph6 strings for \(G_-,G_+\) are respectively
\texttt{FQj\textasciitilde{}o} and \texttt{FQj\textasciitilde{}w}.
They identify G7.763 and G7.764 in the census of Tomar~\cite{tomar,census}.
Theorem 8.34 and Remark 8.35 of version 7 list thirteen exceptions among
the 853 connected graphs on seven vertices. For these two and G7.753
the relaxation \(\kappa(G)\) there strictly exceeds the three-block
bound \(L(G)\). In particular the metric and mass inequalities defining
that relaxation admit examples in products of two stars with excessive
objective. Our proof uses an additional constraint on the price of a label
shared by four sites, including sites reached during a continuous motion.
We make no assertion about G7.753.

\parthead{The three-block lower bound}
In the labeling of Figure 1 assign the seven vertices to blocks by the word
\texttt{0000122}. Grouping factors cannot increase rank, including on every
tensor power. Internal edge tensors become nonzero local factors and can
be removed by linear functionals. The three pairs of blocks have
\(2,8,2\) crossing edges, so at size two we obtain the matrix multiplication
tensor with dimensions \(4,256,4\). This is the grouping bound
of~\cite{wang,tomar}. The rectangular formula~\cite{rectangle} for binary
logarithms \(a,b\ge c>0\) gives the exponent
\[
 a+b+\frac{(\max\{0,(a+b)c-ab\})^2}{4abc}.
\]
Putting \(a=8,\ b=c=2\) gives \(10+16/128=81/8\) for either graph.
The formula over the given field is also proved inside the formalization
as explained in Section~13.

\parthead{Comparison with cut bounds}
The maximum cut is 10. If the poles agree, putting every other vertex on
the opposite side attains 10. Moving a vertex to the poles' side loses two
crossings and gains at most two inside its block. If the poles split, at
most \(5+1+3=9\) edges cross. The semidefinite bound
of Zhou~\cite{zhou2} also leaves a gap. For unit vectors \(u_i\) let
\(a,b,h\) be their sums on \(A,B,H\), and set \(\eta=0,1\) according
as the pole edge is absent or present. Expanding squares gives
\[
 \sum_{ij\in E}\frac{1-\langle u_i,u_j\rangle}{2}
 =\frac{33}{4}+\frac{\|h\|^2}{2}
 -\frac{\|a+h\|^2+\|b+h\|^2}{4}
 +\eta\left(1-\frac{\|h\|^2}{4}\right)\le\frac{41}{4}.
\]
Equality holds with both poles at \(-e_1\), both members of \(B\) at
\(e_1\), and the triangle at \(e_1,(e_1\pm\sqrt{3}e_2)/2\).
Thus the optimum exceeds our exponent by \(1/8\).

\parthead{Spectral data used in the proof}
A spectral point \(F\) on a fixed set of parties is a nonnegative function
on tensors, additive on direct sums, multiplicative on products, monotone
under local linear maps and equal to \(r\) on the unit tensor of size \(r\).
Strassen duality~\cite{strassen,tomar} gives
\(\Rank(T)=\max_F F(T)\).
For a nonempty set \(C\) of parties let \(\Delta_C(2)\) share one binary
index among them, with one-dimensional factors elsewhere. Put
\[
 \delta_F(C)=\log_2 F(\Delta_C(2)),\qquad
 d_F(i,j)=\delta_F(\{i,j\}).
\]
The full list has price one. Products of edge tensors have additive prices,
so the exponent is the maximum sum of edge distances. In the spectral
geometry of~\cite{euclid,tomar} zero distances are identified and the
resulting points admit a price-preserving embedding in a complete
geodesic CAT(0) space. A spectral space here carries prices for tensors
placed at its points. On every finite configuration of positive diameter,
dividing by the price of its full shared label recovers the logarithmic
prices of a spectral point. We use the following consequences, proved in
the accompanying Lean development.

\begin{itemize}
\item Every finite nonempty list in the closed convex hull has shared-label
price at most one. Repeated sites cost nothing extra. A two-site price
is the distance, so the hull has diameter at most one.
\item The initial-vector map \(\log_P\) to the tangent cone preserves
distances from \(P\) and weakly decreases both pairwise distances and
shared-label price. The cone sits convexly in a spectral blow-up.
On a convex Euclidean patch with nonempty relative interior the price
of a finite nonempty list equals its normalized mean width
\[
 W(x)=\sqrt{2\pi}\,\mathbb E\max_i\langle G,x_i\rangle ,
\]
where \(G\) is standard Gaussian. This gives semiperimeter in the plane
and diameter on a line.
\item For nonnegative masses on the original list we have Zhou's
inequality~\cite{zhou1,tomar},
\[
 4\sum_{i<j}m_im_jd(i,j)\le\left(\sum_i m_i\right)^2.
\]
For integer masses, place \(m_i\) vertices of a complete graph at site
\(i\). Grouping the complete graph at these sites cannot increase rank. Its grouped price is therefore at most the complete-graph exponent, which is bounded above by \((\sum_i m_i)^2/4\) by~\cite{khor}. Homogeneity and
continuity give the general case. Repetitions are absorbed by adding masses.
\end{itemize}

\parthead{Notation and order of proof}
From now on relabel census vertices \(0,2,4,1,3,5,6\) in that order
as \(0,1,2,3,4,H_1,H_2\). Thus \(A=\{0,1,2\}\) and \(B=\{3,4\}\). Set
\[
 U_i=\frac{d(i,H_1)+d(i,H_2)}2,\quad z=d(H_1,H_2),\quad Y=d(3,4),
 \quad S=z+Y+\sum_{\{i,j\}\subset A}d(i,j)+2\sum_{i=0}^4 U_i .
\]
Our goal is \(S\le T=81/8\). The smaller graph has score \(S-z\).
Sections 2--7 develop inequalities that use motion. Sections 8--10
derive constraints independent of those trajectories. Section 11 first
uses these latter constraints to justify the range of the motion estimates,
then combines both systems. Section 12 gives the finite contradiction.
Section 13 explains the proof artifacts and Section 14 gives consequences.

We use standard CAT(0) comparison, projection, first variation, flat sectors in the tangent cone and Reshetnyak majorization~\cite{bh,akp}. If \(P\) lies a fraction \(t\) of the way from \(X\) to \(Y\), then
\showeq{
d(P,Z)^2\le(1-t)d(X,Z)^2+t d(Y,Z)^2-t(1-t)d(X,Y)^2. \qquad (\mathrm{1})
}
No dimension bound on the ambient space is used.\par
Suppose \(S>T=81/8\). Fix the poles and maximize \(S\) over all assignments of the five remaining vertices to the five original nonpole sites with repetitions. This finite maximum still exceeds \(T\), with price at most one. Consequently copying a site, interchanging two vertices or repartitioning into a triple and a pair cannot improve \(S\). The objective differences give nonnegative linear forms.\par
\sect{One additional site over a flat patch}
\textbf{Lemma 1.} Suppose a CAT(0) spectral space contains a convex Euclidean patch \(E\) of dimension one or two. Given a finite list in \(E\), one marked member \(O\), and an additional point \(H\), there is a Euclidean comparison of dimension at most \(\dim E+1\) preserving the list in \(E\) and the distance from \(H\) to \(O\). All remaining distances weakly decrease. The width of the comparison list is at most the initial price.\par
\textbf{Proof.} Choose a relative interior differentiability point \(P\) of \(d(\,\cdot\,,H)^2/2\) on \(E\). Local Lipschitz continuity and Rademacher'\(s\) theorem allow such points arbitrarily close to \(O\). The directions of \(E\) at \(P\) span a full Euclidean subspace \(L\) of the tangent cone. For \(V=\log_P H\) and \(q\in L\), first variation and the cone metric give\par
\showeq{
d(V,q)^2=|q-a|^2+b^2,\qquad
a=-\nabla_E(d(\,\cdot\,,H)^2/2)(P),\qquad b^2=|V|^2-|a|^2\ge0.
}
The gradient norm bound follows from the local Lipschitz bound \(d(P,H)\) for half the squared distance at \(P\). If \(b=0\) then \(V\in L\).\par
If \(b>0\), the hull of \(L\) and \(V\) is isometric to the Euclidean hull of \(L\) and \((a,b)\). Indeed, for any base in \(L\) the distances from \(V\) to every point of the base equal the Euclidean comparison distances. For a nondegenerate base the angle at an endpoint is the comparison angle by first variation. The flat triangle lemma identifies all distances between points on the two lateral sides. These identifications on segments from \(V\) are compatible, and the image is convex by uniqueness of geodesics. Its relative interior is nonempty, so the flat-patch price formula applies.\par
Translate the original list in \(E\) back to its fixed coordinates. As \(P\) tends to \(O\) the distance to the marked point tends to \(d(O,H)\) by the triangle inequality. The extra coordinate vector stays bounded in a fixed Euclidean space and has a convergent subsequence. Width is continuous, since the change of the maximum of Gaussian projections is bounded by the maximum displacement times \(|G|\). This proves the claim.\par
\textbf{Midpoint consequence.} Consider a triangle with base length \(x\), remaining lengths \(a\),\(b\) and distance \(R\) from the third vertex to the midpoint \(O\). Take logs at \(O\). The base endpoints lie on opposite rays. Apply Lemma 1 to their segment with \(O\) marked, retaining a planar triangle with median \(R\), base \(x\) and sides \(p\le a,\ q\le b,\ p+q\le 2-x\). For \(x=0\) use \(R=a=b\le1\). The median identity gives\par
\showeq{
4R^2\le\min\{2a^2+2b^2-x^2,\quad
4(1-x)+(2a+x-2)^2+(2b+x-2)^2,\quad(2-x)^2\}. \qquad (\mathrm{2})
}
For the middle bound, if \(p,q\le 1-x/2\) then \(R^2\le1-x\). If \(p\) is larger, substituting \(q\le2-x-p\) gives \(R^2\le1-x+(p+x/2-1)^2\), and similarly for \(q\). The last bound follows from \(R\le(p+q)/2\).\par
\sect{Two active directions}
At \(P\) suppose the squared distances to \(A_+,A_-\) are \(f+2\sigma,f-2\sigma\), where \(f>2\sigma\ge0\). The two initial vectors lie in a Euclidean sector of the tangent cone, possibly a line or a ray. In this section and the next, let \(T\) locally denote half their chord length. For \(T>0\) choose coordinates so that\par
\showeq{
U_\pm=(d_0\pm T,Y_0),\qquad d_0T=\sigma,\qquad
f=T^2+d_0^2+Y_0^2,\qquad Y_0\ge0.
}
Suppose \(d(P,H)\ge s>\sqrt{f+2\sigma}\) and the price of \(P,A_+,A_-,H\) is at most one. For every \(\beta>0\) we claim\par
\showeq{
s^2(\beta+T^2)\le ((1-M)^2+\beta)(\beta+f+\sigma^2/\beta),\qquad
M=\frac{\sqrt{f+2\sigma}+\sqrt{f-2\sigma}}2. \qquad (\mathrm{3})
}
\textbf{Proof.} After taking logs at \(P\), use Lemma 1 on the convex hull of the origin and the two initial vectors with the origin marked and the pole as the extra point. Shorten the pole vector to length \(s\). This can only decrease width since the origin is present.\par
We recall the Euclidean Gaussian comparison principle in the required normalization. If all pairwise distances weakly decrease, \(W\) weakly decreases. To see this, take independent centered Gaussian vectors \(X\) and \(Y\) whose coordinates are the projections of the new and old lists, respectively. Apply the smooth maximum \(\lambda^{-1}\log\sum_i e^{\lambda x_i}\) to \(\sqrt{1-t}X+\sqrt{t}Y\) for \(\lambda>0\). Gaussian integration by parts gives the following derivative of its expectation for \(0<t<1\)\par
\showeq{
\frac\lambda4\sum_{i,j}\mathbb E[p_i p_j]
\left(\mathbb E(Y_i-Y_j)^2-\mathbb E(X_i-X_j)^2\right)\ge0,
\qquad p_i=\frac{e^{\lambda x_i}}{\sum_j e^{\lambda x_j}}.
}
Indeed the Hessian is \(\lambda(\operatorname{diag}p-pp^\top)\), and contracting it against half the covariance difference gives the displayed expression. The argument works for singular covariances by using the underlying independent normal coordinates. Now send \(\lambda\) to infinity. The approximation error is bounded by the logarithm of the list size divided by \(\lambda\).\par
Keep the first coordinate of the pole and rotate its remaining component onto the positive second axis. Distances to both vectors weakly decrease. On the upper semicircle clamp its argument to the interval between the arguments of the two vectors. Again distances weakly decrease. By comparison the resulting planar list has width at most one. Write the new pole as \(s(t,c)\), \(t^2+c^2=1\). The segment to the pole from the origin meets the chord since \(s\) exceeds both vector lengths. Thus the tour \(0,U_+,s(t,c),U_-,0\) traces the perimeter of the convex hull, including in collinear cases. The sum of the distances from the pole to the chord endpoints is at most \(2(1-M)\).\par
The ellipse with these foci has semiaxes \(1-M,\sqrt{(1-M)^2-T^2}\). Bounding its support in direction \((t,c)\) yields\par
\showeq{
s-d_0t-Y_0c\le\sqrt{(1-M)^2-T^2c^2}.
}
The left side is positive since the ellipse center is closer to the origin than \(s\). Square and add \(\beta(t^2+c^2)\). The minimum of\par
\showeq{
(s-d_0t-Y_0c)^2+\beta t^2+(\beta+T^2)c^2
}
over unrestricted \(t\),\(c\) is \(s^2/(1+d_0^2/\beta+Y_0^2/(\beta+T^2))\). Substituting \(f\) and \(\sigma\) gives (3).\par
\sect{Comparison on an expanding ball}
Fix a center \(B\), endpoints \(A_\pm\) and a pole \(H\), with list price at most one. Let \(\sigma(r)\ge0,\ f(r)>2\sigma(r)\) be continuous piecewise smooth functions on a compact interval starting at zero, with right derivatives except at the terminal point. Set\par
\showeq{
F(r)=\min_{d(P,B)\le r}\max_{\varepsilon=\pm1}
\{d(P,A_\varepsilon)^2-2\varepsilon\sigma(r)\}.
}
The minimum occurs in the closed convex hull of \(B,A_\pm\). Projection onto this hull preserves feasibility and weakly decreases the objective. By (1) the maximum satisfies the same strong convexity inequality as each squared distance. Applying it at midpoints shows a minimizing sequence is Cauchy, and gives uniqueness. Both hull and ball are closed and convex. To decrease the radius, move the previous minimizer toward \(B\) by the decrease in radius, stopping at \(B\) if needed. Each squared distance changes by at most twice the displacement. With nested balls and continuity of the shift this proves continuity of \(F\).\par
\textbf{Lemma 2.} Suppose \(F(0)\le f(0)\), and at every nonterminal time put \(g=-f'_+/2>0,\ \alpha=-\sigma'_+\ge0\). Suppose there exist \(q,\beta,s\), possibly depending on the time, such that\par
\showeq{
q>\alpha^2,\quad f-g^2-\alpha^2>2|\sigma-g\alpha|,\qquad
(q-\alpha^2)(f-g^2-q)\ge(\sigma-g\alpha)^2, \qquad (\mathrm{4})
}
\showeq{
d(B,H)-r\ge s>\sqrt{f+2\sigma},\quad\beta>0,\qquad
s^2(\beta+q)>((1-M)^2+\beta)(\beta+f+\sigma^2/\beta), \qquad (\mathrm{5})
}
with \(M\) from (3). Then \(F(r)\le f(r)\) throughout the interval.\par
\textbf{Proof.} Otherwise take the left endpoint of a component of the open set \(F>f\). There \(F=f\). Let \(P\) minimize the objective and \(U_\varepsilon=\log_P A_\varepsilon\), with active signs those attaining \(f\). There cannot be a direction \(e\) of norm at most one in the sector of the active vectors satisfying\par
\showeq{
\langle U_\varepsilon,e\rangle>g+\varepsilon\alpha
}
for all active signs. Here the inner product denotes the product of lengths times the cosine of the angle. Indeed, we could shrink \(e\) slightly while retaining strictness and approximate it by an initial vector of an actual geodesic. These vectors are dense by construction of the tangent cone. Moving at this velocity for a small positive time stays inside the expanding ball by the triangle inequality. First variation would improve strictly relative to \(f\) on the active signs, and inactive signs retain their slack. This contradicts strict excess to the right. The ball in the definition of the minimum allows trial points outside the hull.\par
With a single active sign the direction toward its endpoint works by \(f+2\varepsilon\sigma>(g+\varepsilon\alpha)^2\) from (4). Both signs are therefore active. We show that \(T^2\ge q\), where \(2T=|U_+-U_-|\). For weights \((1\pm l)/2\), \(-1\le l\le1\), the squared norm of the mean vector minus \((g+l\alpha)^2\) equals\par
\showeq{
f-g^2-T^2+2l(\sigma-g\alpha)+l^2(T^2-\alpha^2).
}
If \(T^2<q,\ |l|<1\), replacing \(T^2\) by \(q\) strictly decreases this expression to a nonnegative one by (4). For \(l=\pm1\) strict positivity follows from the second condition of (4). Hence the norm of every weighted mean strictly exceeds \(g+l\alpha\).\par
Consider the image of the closed unit disk under \(e\mapsto(\langle U_\pm,e\rangle-g\mp\alpha)_\pm\). If it misses the open positive quadrant, separation gives nonnegative weights of sum one for which the maximum weighted sum over the image is nonpositive. This contradicts the preceding conclusion. Project a successful \(e\) orthogonally onto the closed convex cone generated by \(U_\pm\). Its norm cannot increase and its products with the generators cannot decrease. This also handles a degenerate sector. Such an \(e\) is impossible. Hence \(T^2\ge q>0\).\par
Now apply (3) at \(P\). The price remains admissible by the hull property and \(d(P,H)\ge d(B,H)-r\). Inequality (3) contradicts (5), as required.\par
\sect{A common division point}
Write \(d(A_+,B)=y\ge x=d(A_-,B)\), \(m=(x+y)/2\), \(d=(y-x)/(x+y)\), setting \(d=0\) when \(m=0\). Bare \(d\) denotes this ratio. Put \(2X=d(A_+,A_-)\). Give the nearer endpoint weight \((1+s)/2\) in the division point \(O_s\), where \(-1<s<1\). Let \(\rho_s=d(O_s,B)\). Break ties consistently. Write \(v\) for the mean distance from \(B\) to the poles. In Lemma 2 choose a pole at distance at least \(v\).\par
For \(0<m\le7/25\) let \(R=(1-v)/m\). Use dimensionless time \(t\) with physical radius \(mt\), and set\par
\showeq{
f(mt)=m^2(F_0(t)+u(t)d^2),\qquad \sigma(mt)=m^2d\,k(t),
\qquad F_0(0)=u(0)=k(0)=1 .
}
The initial comparison follows from \((1\pm d)^2=1+d^2\pm2d\). In fact upper bounds \(m(1\pm d)\) on the two signed distances suffice. For each rectangle \(L\le m\le W,\ l\le R\le R_0\) we use one path for all \(0\le d\le D\). Sections 6 and 7 establish admissibility.\par
At terminal time \(t\) the minimizer in Lemma 2 has squared distances to the endpoints bounded by \(m^2(F_0+ud^2\pm2dk)\). By (1) its squared distance to \(O_s\) plus \((1-s^2)X^2\) is at most \(m^2(F_0+ud^2-2skd)\). Thus by the triangle and Cauchy inequalities, for \(b\ge0\),\par
\showeq{
X+b\rho_s\le m\left[bt+
\sqrt{\left(\frac1{1-s^2}+b^2\right)(F_0+ud^2-2skd)}\right]. \qquad (\mathrm{6})
}
For \(c,e>0\) add \(cv\) and use the bounds on \(R\) and \(m\) to obtain\par
\showeq{
X+b\rho_s+cv\le c+e + m\,H_s(d),
}
\showeq{
H_s(d)=bt+\sqrt{(1/(1-s^2)+b^2)(F_0+ud^2-2skd)}-cl-e/W . \qquad (\mathrm{7})
}
Outside \(L_{\min}\le m\le7/25,\ 0\le R\le R_{\max}\), still with \(m\le7/25\), take a path of zero duration and subtract \(\min\{e/L_{\min},cR_{\max}\}\) in place of \(cl+e/W\). At \(m=0\) we have \(X=\rho_s=0\).\par
For \(d>D\) move \(B\) toward the farther endpoint by \(a=m(d-D)\). The two signed distances are now bounded by \(m(1\pm D)\). The mean pole distance changes by at most \(a\). Apply (7) with the same \(m\), parameter \(D\) and the new \(v\), choosing the appropriate rectangle again. Signed endpoints and division point remain fixed. This is valid by the observation on initial upper bounds. On returning to the original center we get the extension \(H_s(D)+(b+c)(d-D)\), using at \(D\) an upper envelope over all rectangles. Added centers lie in the hull.\par
Apply (7) with \(B\) at each of the two sites of the separate edge, using \textbf{the same physical division point}. If the nearer endpoints differ, reverse the sign of \(s\) for the second bound. The two columns may have their own \(t\), \(b\), \(c\), \(e\), \(D\) and paths. Divide by the respective positive \(b\) and add, using \(\rho_{s,3}+\rho_{s,4}\ge Y\) in a common orientation. For zero shift we also have \(\rho_0\ge v+X-1\) by (2) for each pole and the triangle inequality. All the extra variables are thus eliminated.\par
\sect{Certifying entire steps}
In \texttt{curves.py} a node bisects a rectangle along either coordinate. A leaf specifies a list of six-tuples \((h,g,a,b,j,\eta)\). Here \(g\) and \(b\) are local step parameters. Let \(r\) be the dimensionless start time, \(\theta\in[0,h]\) the local time, and \((x,u,k)\) the initial state. Put \(\xi=d^2,\ H=D^2\). Along the step use\par
\showeq{
x_\theta=x-2g\theta+j\theta^2,\quad
u_\theta=u+\eta\theta,\quad k_\theta=k-a\theta,\quad
G=g-j\theta-\eta\xi/2,\quad U=x_\theta+u_\theta\xi .
}
In Lemma 2 set \(f=m^2U,\ \sigma=m^2d k_\theta\). Physical rates are \(mG,mda\). Use \(\beta=mb,\ s=1-m(R_0+r+\theta)\), giving \(s\le v-m(r+\theta)\). The threshold in (4) is \(m^2Q\).\par
\textbf{Rates.} Check \(h,b>0,\ j\ge1,\ a,\eta\ge0,\ k_h\ge0,\ g-jh-\eta H/2>0\). Choose \(Q\) by bilinear interpolation at the four corners in \(\theta,\xi\). The semidefinite condition in (4) concerns\par
\showeq{
\begin{pmatrix}
Q-\xi a^2 & d(k_\theta-aG)\\
d(k_\theta-aG) & U-G^2-Q
\end{pmatrix}. \qquad (\mathrm{8})
}
At each time endpoint \texttt{pivot} uses \(Q(0)=x_\theta-(g-j\theta)^2>0\) and a rational value \(Q(H)\), checking\par
\showeq{
\min\{Q(0),Q(H)-Ha^2\}>D\max_{\xi=0,H}|k_\theta-aG|,\qquad
\frac{U(H)-G(H)^2-Q(H)}H\ge
\max_{\xi=0,H}\frac{(k_\theta-aG)^2}{Q-\xi a^2}.
}
At a fixed time endpoint \((U-G^2-Q)/\xi\) is affine and nonincreasing in \(\xi\), using its extension at zero. The squared affine function divided by a positive affine function on the right is convex. This proves positive semidefiniteness throughout the \(\xi\) interval. At fixed \(\xi\) the lower diagonal entry is concave in \(\theta\) since \(j-j^2\le0\), and the other entries are affine. This covers the full step. The first diagonal entry strictly exceeds the absolute off-diagonal entry throughout. By the determinant inequality the trace is strictly greater than twice that absolute value, as required in (4).\par
\textbf{The half-sum of roots.} In the quadratic Bernstein basis in \(\theta/h\), the controls of \(x_\theta\) are \(x,x-gh,x_h\). For \(u_\theta,k_\theta\) take initial value, mean of endpoints and final value. Check each triple \((X,V,K)\) of controls for \(X>DK,\ V,K\ge0,\ XV\ge K^2,\ X+VH>2DK\). Then \(X+Vd^2-2dK\ge (X-dK)^2/X>0\). Also check\par
\showeq{
1-W(R_0+r+h)> W\sqrt{X+VH+2DK}.
}
This ensures the required lower bound on \(s\) relative to the larger root in (5).\par
Let \(\lambda\) be the square of the mean of \(\sqrt{X+V\xi\pm2dK}\). It is the larger root of \(\lambda^2-(X+V\xi)\lambda+\xi K^2=0\). The polynomial is nonpositive at \(X\). Thus \(\lambda\ge X\), and substitution gives \(\lambda\ge X+\xi A\) with \(A=V-K^2/X\). Take \(I\le1/\sqrt{X+VH}\) with \(I\ge W\) and \(\widehat x\le\sqrt X\) by downward rounding to thirteen decimal places. Using the derivative of \((1-m\sqrt z)^2\) up to \(X+VH\) gives\par
\showeq{
(1-m\sqrt\lambda)^2\le1-2m\widehat x+m^2 X-m\xi A(I-m).
}
The half-sum of roots is concave in the two radicands. The function \((1-mt)^2\) is decreasing and convex on the required range. Averaging the control bounds with Bernstein weights therefore bounds the actual \((1-M)^2\) from above. Write \(N,I_*,J_*\) for the interpolants of \(\widehat x,AI,A\).\par
\textbf{Polynomial sign.} Put \(K_*=R_0+r+\theta,\ Z=\xi k_\theta^2/b\). For the last strict inequality in (5) it suffices to prove positivity of\par
\showeq{
\begin{aligned}&\frac{(1-mK_*)^2(b+mQ)
-(1+m(b-2N)+m^2x_\theta)(b+mU+m^2 Z)}m
\\ &\qquad+\xi(I_*-mJ_*)(b+mx_\theta).\end{aligned} \qquad (\mathrm{9})
}
Indeed, insert the upper bound on \((1-M)^2\), cancel two factors of \(m\), then decrease the nonnegative correction by replacing \(b+mU+m^2 Z\) with \(b+mx_\theta\). The numerator of the fraction has zero constant term in \(m\). The resulting polynomial has degrees at most \(1,3,4\) in \(\xi,m,\theta\) respectively. For \(\xi=0,H\) use values and derivatives at \(L,W\) to obtain the cubic Bernstein controls in \(m\). For each of these recover five quartic controls from the values at \(0,h/4,h/2,3h/4,h\). The functions \texttt{cubic} and \texttt{fourth} can be checked on monomials up to the corresponding degree. All controls are strictly positive. The Bernstein basis consists of nonnegative functions summing to one. This proves the sign of (9) on the whole rectangle and step. Right derivatives apply at junctions.\par
\sect{Support families and linear inequalities}
The table gives the data for positive radius coefficient \(b\). The first column identifies \texttt{family*.gz}. Throughout this table \(L_{\min}=0.015,\ R_{\max}=0.8\).\par
\begin{center}\small\begin{tabular}{@{}lrrrr@{}}\toprule
{File} & {D} & {b} & {c} & {e}\\
\midrule
{2} & {0.30} & {0.40} & {0.24} & {0.00270}\\
{5} & {0.40} & {0.40} & {0.24} & {0.00270}\\
{27} & {0.225} & {0.60} & {0.125} & {0.00160}\\
{28} & {0.225} & {0.26} & {0.315} & {0.00415}\\
{31} & {0.175} & {0.4387} & {0.21446} & {0.00322}\\
{33} & {0.30} & {0.60} & {0.13} & {0.00185}\\
\bottomrule\end{tabular}\end{center}
For fixed \(s,d=i/40\) each tabulated upper bound is checked for all paths of that family, including the zero path outside the rectangle. Every path ends with \(F_0u\ge k^2\). The root in (7) is convex in \(d\) because up to a constant factor it is the norm of\par
\showeq{
\left(\sqrt{F_0}-skd/\sqrt{F_0},\quad d\sqrt{u-s^2k^2/F_0}\right).
}
Thus linear interpolation of adjacent node bounds is valid. Above \(D\) use the transfer of Section 5. On a grid-aligned interval join the two endpoint bounds and lift the line to cover every intermediate node. For a singleton use a constant. If the line is \(p+q d\), (7) yields\par
\showeq{
2b\rho_s\le(p-q)x+(p+q)y+2(c+e)-2cv-2X. \qquad (\mathrm{10})
}
This includes degenerate pairs by Section 5.\par
For a separate family with \(b=s=0\) take \(D=0.1,\ c=0.415,\ e=0.0045,\ L_{\min}=0.012,\ R_{\max}=0.92\). Use the tangent \(\sqrt{F_0+u\xi}\le(2F_0+u\xi)/(2\sqrt{F_0})\). With \(p=1.65,\ M_0=0.647\) verify at both endpoints of \(0\le\xi\le D^2\) that the tangent is bounded by \(M_0+p\xi+cl+e/W\). Outside the starting rectangle use \(X\le m\). This gives\par
\showeq{
X+cv\le c+e + m\left[M_0+p\min(d,D)^2+c\max(d-D,0)\right].
}
The bracketed function is convex by \(2pD\le c\), so use its chords on subintervals. Some leaves use the weaker \(M_0=0.649\), valid since \(m\ge0\). All family rectangles are independent of endpoint order.\par
\parthead{Example of the choice of division point}
Consider trial lengths with a common nearer endpoint for both centers. Take \(x=0.155,\ y=0.245,\ X=0.17,\ v=0.932,\ Y=0.205\), so \(m=0.2,\ d=9/40\). These numbers illustrate one test, with no assumption that the table is realizable.\par
For family 2 inequality (10) gives\par
\showeq{
Y\le\frac{2}{0.4}\left(0.2427+0.2H_s(9/40)-0.17-0.24\cdot0.932\right).
}
Here we substitute the certified upper envelope for \(H_s\) at the grid point. At \(s=0.25\) the entry is 0.944335 and the nearer endpoint has weight \(5/8\).\par
\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}lrrrrrrr@{}}\toprule
{Shift} & {0} & {0.05} & {0.10} & {0.15} & {0.20} & {0.25} & {0.30}\\
\midrule
{Bound on Y} & {0.219576} & {0.209787} & {0.201817} & {0.195659} & {0.191352} & {0.189435} & {0.190234}\\
\bottomrule\end{tabular}\end{center}
The midpoint test admits the indicated \(Y\). Choosing \(s=0.25\) gives \(Y\le0.189435\) and excludes it. In the proof each shift is chosen for a whole interval and the orientation of the endpoints is always taken into account.\par
\sect{Masses and four points}
Use a formal site \(h\) for the two poles. Set \(D_{ih}=U_i\) and use actual distances elsewhere. These averages satisfy triangle inequalities and \(2U_i\ge z\). Averaging the square of a distance to a pole gives its squared mean plus a term in \([0,z^2/4]\) by the triangle inequality. In each inequality involving \(h\) take a real pole first, then average.\par
Let \(M_{ij}=1-2D_{ij}\), with diagonal entries one except for \(M_{hh}=1-z\). Splitting the mass at \(h\) equally between the poles gives \(x^\top Mx\ge0\) for every nonnegative \(x\) by Zhou. For \(\sum x_i=1\) set \(g=Mx,\ u_i=x_ig_i\). As \(|M_{ij}|\le1\), the vector \(x-u\) is nonnegative. Hence\par
\showeq{
0\le(x-u)^\top M(x-u)
\le x^\top Mx-2\sum_i x_i g_i^2+\left(\sum_i x_i|g_i|\right)^2
\le x^\top Mx-\sum_i x_ig_i^2 . \qquad (\mathrm{11})
}
For integer masses multiply the last inequality by the cube of their total. These are rows \texttt{v}.\par
For four points majorize a closed geodesic polygon in the Euclidean plane by Reshetnyak'\(s\) theorem. Boundary arcs corresponding to the sides are straight, since their length equals the distance between the endpoint images under a nonexpanding map. Thus the sides are preserved and the diagonals may increase. Degenerate polygons are allowed. Ptolemy'\(s\) inequality follows. Each term is linear in distances to a single pole, allowing averaging.\par
If the diagonal lengths are \(x\),\(y\) and the two sums of opposite sides are \(p\),\(q\) then\par
\showeq{
2x^2+2y^2\le p^2+q^2 . \qquad (\mathrm{12})
}
Indeed the sum and difference of the oriented diagonals are sums of the corresponding oriented sides. Apply the parallelogram identity in the plane. For a formal site \(h\) add \(z^2/2\) on the right and discard the variance on the left.\par
On segments ik and jl give the first endpoints weights \(r,t\in[0,1]\). Applying (1) twice bounds the nonnegative squared distance between the division points by\par
\showeq{
rtD_{ij}^2+r(1-t)D_{il}^2+(1-r)tD_{kj}^2+(1-r)(1-t)D_{kl}^2
-r(1-r)D_{ik}^2-t(1-t)D_{jl}^2 .
}
For \(l=h\) add \((1-t)z^2/4\). These are rows \texttt{d}.\par
Let \(O\) be the midpoint of ik, \(p\) one endpoint and \(O_s\) a fraction \(s\in[0,1]\) of the way from \(O\) to \(p\). If \(R_j\) is any right-hand bound in (2) for \(j\) over ik, then\par
\showeq{
4d(j,O_s)^2\le (1-s)R_j+4sD_{jp}^2-s(1-s)D_{ik}^2 .
}
For \(j=h\) this bounds the mean square. Add \(z^2,2z^2,0\) to the three respective bounds \(R_j\), and \(sz^2\) to the second term. For one common division point sum the estimates for \(j\) and \(l\) with weights \(1-t,t\). The sum is at least \(4t(1-t)D_{jl}^2\) by the triangle and Cauchy inequalities. For \(l=h\) use the square of the mean on the right. These are rows \texttt{o}, and at \(s=0\) also \texttt{j} with the weights interchanged.\par
\sect{First variation and a quadratic potential}
Along a unit-speed geodesic let \(r\) and \(s\) denote distances to two sites and put \(t=1-s\). All sites lie in the hull of a list of price at most one. Taking logs at a point of the geodesic places the origin and the two targets in a flat sector. By semiperimeter the third side is at most \(2-r-s\). For the angle \(\theta\) between the rays the cosine rule gives\par
\showeq{
1-\cos\theta\le2\gamma,\qquad
\gamma=\min\{1,(1-r)t/(r(1-t))\}.
}
If the denominator vanishes use 1. By first variation and the triangle inequality for angles, almost everywhere for \(a,b\ge0\),\par
\showeq{
|a r'-b s'|\le\sqrt{(a-b)^2+4ab\gamma}. \qquad (\mathrm{13})
}
Indeed, the angles to the direction of motion differ by at most \(\theta\). The difference of weighted cosines is a projection of the difference of planar vectors of lengths \(a\) and \(b\) with these arguments.\par
For \(u\ge v>0,\ k=1+v\) use\par
\showeq{
\Phi(r,t)=r^2/2+rt+ur+vt,\quad a=r+t+u,\quad b=r+v .
}
For \((u,v)=(0.20,0.06),(0.17,0.10),(0.24,0.04),(0.19,0.07)\) we have\par
\showeq{
|\Phi'|\le u+v-2vr+(3+2v)t=a+b-2k(r-t).
}
For \(t\ge r\) this follows directly from (13). Otherwise the right side is nonnegative, and its square minus the squared bound in (13) is\par
\showeq{
\frac{4(r-t)}{r(1-t)}
\left[(r+t+u)(r+v)-kr(1-t)((2-k)r+(1+k)t+u+v)\right].
}
The bracketed polynomial is nonnegative. For subintervals of \(0\le r\le1\) the function \texttt{check\_angle} tests its three quadratic Bernstein controls in \(r\) as quadratics in \(t\). It suffices that \(A,C\ge0,\ \min(0,B)^2\le4AC\) for each \(A+Bt+Ct^2\). Both halves of every subdivided interval are tested recursively.\par
On ij of length \(L\) integration of \(\max(r_i-x,r_j-L+x)\) gives\par
\showeq{
\int_0^L r\ge L(r_i+r_j)/2-L^2/4+(r_i-r_j)^2/4
}
The same holds for \(s\). Substitute these lower bounds in the integral bound on \(|\Phi'|\) to control both signs of the potential difference. Use distance \(r\) to a third nonpole and \(s\) to a pole. Averaging over poles preserves the potential difference and the subtracted squared difference in \(s\) can be replaced by the square of its mean. This gives \texttt{Geometry.angular}.\par
For \(r,s>0\) the bound \(\gamma\le c<1\) follows from \(s\ge(1-r)/(1-(1-c)r)\). For \(0<c<1\) this rational function is concave. Its tangent at \(\tau\in(0,1)\) is \(q-kr\) where\par
\showeq{
k=\frac{c}{(1-(1-c)\tau)^2},\qquad q=\frac{1-\tau}{1-(1-c)\tau}+k\tau.
}
Thus \(s+kr\ge q\) suffices. Since \(q>1,\ q-k>0\) it also ensures positivity of both distances.\par
\sect{Necessary conditions under strict excess}
Distribute mass 5 among \(A\cup B\) with nonnegative weights \(w_i\), and put mass 2 at each pole. Expanding Zhou'\(s\) bound gives\par
\showeq{
2(S-T)+2z\le 2\left(\sum_{\{i,j\}\subset A}D_{ij}+Y\right)
-\sum_{0\le i<j\le4} w_i w_jD_{ij}
+4\sum_{i=0}^4(1-w_i)U_i. \qquad (\mathrm{14})
}
Here \(T=81/8\) again. The right side is positive under strict excess. We use three types of masses. Denote the members of \(A\) by \(I\),\(K\),\(Q\) and those of \(B\) by \(J\),\(P\).\par
\textbf{Two close pairs.} Write \(x=D_{IK},\ y=Y\), and let \(p\le l\) be the length sums of the two matchings between \(\{I,K\}\) and \(B\). Put \(L=p+l\). With\par
\showeq{
w=4/25,\quad u=1-w^2,\quad a=u-2w,\quad b=u+2w,\quad R=1.451
}
we have \(ax+by\le Rp+u(l-p)\). Majorize the cycle I,\(J\),\(K\),\(P\) as in Section 8. In the plane write the weighted sum of diagonal lengths by taking scalar products with unit vectors along them. The sum and difference of the oriented diagonals are bounded in norm by \(p\) and \(l\) in some order. With a suitable sign of the unit vector \(f\) this gives the upper bound\par
\showeq{
\tfrac12 p|ae+bf|+\tfrac12 l|ae-bf|
}
For the portion with coefficient \(p\) use \((|ae+bf|+|ae-bf|)/2\le\sqrt{a^2+b^2}\le R\), and for the rest use \((a+b)/2=u\). For a diagonal of zero length use an arbitrary unit vector.\par
Assign masses \(1+w\) to I,\(K\), \(1-w\) to \(J\),\(P\) and 1 to \(Q\). The right side of (14) equals \(ax+by-uL\) plus the sum of differences of\par
\showeq{
V(i)=(1-w)D_{iQ}-4wU_i
}
over the shorter matching, taking the site in \(A\) first. The first expression is at most \(-(2u-R)p\). If along both matched segments we have \(\gamma\le c=12/125\) for distances \(r\) to \(Q\) and \(s\) to either pole, (13) bounds the sum of differences from above by\par
\showeq{
\sqrt{(1-5w)^2+16w(1-w)c}\ p\le(2u-R)p .
}
This would contradict (14). Thus for each tangent of Section 9 at this \(c\), at some point of one matched segment and for some pole we have \(s+kr<q\). If the segment endpoints are \(i\),\(j\), then\par
\showeq{
U_i+U_j+k(D_{iQ}+D_{jQ})-2q-z < (1+k)D_{ij}.
}
Here we used the triangle inequality and the lower bound \(U_i-z/2\) for the distance to either pole. Bound the terms at the other two vertices by the corresponding terms at \(i\),\(j\) plus a total of \((1+k)(x+y)\). Since \(2D_{ij}\le L\), this gives\par
\showeq{
\sum_{i\in\{I,K,J,P\}}(U_i+kD_{iQ}-q)-2z
\le (1+k)(x+y+L). \qquad (\mathrm{15})
}
Use \(\tau=3/8,1/2,9/16,2/3\) for every \(Q\).\par
\textbf{One short edge.} Let \(e=D_{QJ},\ L=D_{IP}+D_{KP}\) and\par
\showeq{
R_0=(D_{PQ}+Y-e)/2,\qquad S_0=(U_Q+U_J-e-z)/2 .
}
These bound the distances to \(P\) and to either pole from below along JQ. For \((c,H)=(2/5,9/2)\) or \((1/2,61/10)\) use the tangent at \(\tau=3/8\). We claim\par
\showeq{
S_0+k R_0\le q+k H L. \qquad (\mathrm{16})
}
Otherwise \(S_0+kR_0>q,\ R_0>HL\), since \(S_0\le1\). In (14) assign \(1+w\) to \(Q\), \(1-w\) to \(J\) with \(w=1/7\) and unit masses elsewhere among the nonpoles. Let \(\Delta\) mean value at \(Q\) minus value at \(J\). Write \(r_i\) for distance to \(i\) and \(U\) for mean distance to the poles. The right side of (14) becomes\par
\showeq{
D_{IK}-L-(1-w^2)e+
\Delta[(1-w)(r_I+r_K)-(1+w)r_P-4w U].
}
Here \(D_{IK}\le L\). Along JQ the absolute difference of derivatives of \(r_i,r_P\), for \(i=I,K\), is at most \(D_{iP}/(R_0-L)\). Both lengths are at least \(R_0-L>0\) and the distance between the logs is at most \(D_{iP}\). The cone cosine rule bounds the distance between the unit vectors by this last bound divided by the smaller length. Now use first variation as in (13).\par
Replacing both derivatives by that of \(r_P\) leaves the derivative of \((4/7)(r_P-U)\), bounded in absolute value by \(8\sqrt{c}/7\) by (13) and averaging. Including the error gives\par
\showeq{
8\sqrt c/7 + 6/(7(H-1))\le 48/49=1-w^2.
}
Integration gives a contradiction. When \(e=0\) the difference is already zero.\par
In the same notation we also have\par
\showeq{
S_0+\frac{36}{49}R_0\le 1+\frac85 L. \qquad (\mathrm{17})
}
Under a violation \(R_0>0\). Put \(x=L/R_0,\ A=6/7,\ B=3/4,\ C=8/5\). Then \(x<A^2/C<1\). For \(u=x/(1-x)\) we have \(A-Bu>0\) by \(C\ge A(A+B)\). Also \((A-Bu)^2\ge A^2-C x\). After multiplication by \(1+u\) the difference is \(u\) times \(C-2AB+(B^2-2AB)u+B^2u^2\), nonnegative by its discriminant. Along JQ for \(r=r_P\) and distance \(s\) to either pole, \(s\ge S_0>1-(A^2-Cx)R_0\ge1-(A^2-Cx)r\). Thus \(1-r\le s,\ \gamma\le A^2-Cx\). In the preceding derivative estimate we can use\par
\showeq{
\frac87(A-Bu)+\frac67u=48/49 .
}
This contradiction proves (17). Conditions (15)--(17) give 30 rows in total.\par
\textbf{A short matching.} We now prove\par
\showeq{
50(D_{IJ}+D_{KP})>Y \qquad (\mathrm{18})
}
for distinct I,\(K\) in \(A\) and distinct \(J\),\(P\) in \(B\). Interchange the pairs if necessary so that \(D_{JQ}\ge D_{PQ}\). Set \(e=D_{IJ},\ f=D_{KP}\) and suppose \(50(e+f)\le Y\). Now \(\Delta\) means value at I minus value at \(J\). With masses \(1+w,1-w\) at I,\(J\) and other nonpole masses one, the right side of (14) equals\par
\showeq{
D_{KQ}-D_{PQ}-f-(1-w^2)e+
\Delta[(1-w)r_Q-4wU]+(1-w)\Delta(r_K-r_P)-2w\Delta r_P .
}
The first three terms sum to a nonpositive value. If \(e=0\) we immediately have a contradiction. Otherwise the distances to \(K\),\(P\) along JI are at least \(Y-e-f\ge49(e+f)>0\).\par
Take \(w=0.03,\ t=0.32,\ c=0.46,\ \nu=1/49\). We claim for the tangents in Section 9 that\par
\showeq{
(U_I+U_J-e-z)/2+k(D_{IQ}+D_{JQ}-e)/2\le q . \qquad (\mathrm{19})
}
A violation implies \(r_Q>0\), and for \(Q\) and either pole we have \(\gamma\le c\). Also \(D_{QP}\le D_{QJ}\le r_Q+e\le r_Q+\nu r_P\). At the current point along JI the cosine of the comparison angle between \(Q\) and \(P\) is at least \(-\nu\), hence so is the cosine of the actual angle. As in the proof of (16) we get \(|r_K'-r_P'|\le\nu\). Split the remaining derivative into \((1-w-t)r_Q'-4wU'\) and \(tr_Q'-2wr_P'\). The total bound is\par
\showeq{
\sqrt{(1-5w-t)^2+16w(1-w-t)c}+
\sqrt{t^2+4w^2+4tw\nu}+(1-w)\nu\le1-w^2 .
}
The last comparison follows by squaring twice with sign checks. Integration contradicts positivity in (14), proving (19).\par
The first integer combination in Section 12 finishes the proof of (18). It includes \(Y-50(e+f)\), \(D_{JQ}-D_{PQ}\) and eleven instances of (19) with \(100\tau\in\{15,20,\ldots,60,70\}\). By symmetry of the two blocks it suffices to use \(I,K,Q,J,P=0,1,2,3,4\). The certified residual is negative. In all subsequent branches we may therefore use the six weak consequences of (18).\par
\sect{Covering the distance space}
First prove \(m<7/25\) for any two entries of a single column of distances between \(A\) and \(B\). Otherwise take a column maximizing the sum of the two largest entries as the first column and sort it in increasing order. Six orders remain for the second column. For second order \((i,j,k)\) we have\par
\showeq{
D_{13}+D_{23}\ge14/25,\qquad
D_{13}+D_{23}\ge D_{j4}+D_{k4}.
}
Only Section 1, Sections 8--10 and the integer combinations of Section 12 are used here. The outer tree splits distance intervals at thresholds in thousandths. Each leaf has a strictly negative certified residual. Thus every pair mean is below the threshold regardless of labeling. In particular this bound does not rely on any trajectory estimates.\par
For the inner tree choose the first column anew by the largest ratio \(d\) of Section 5, and sort it in increasing order. In each column the largest ratio is attained by its extremes. For second order \((i,j,k)\) we get\par
\showeq{
D_{23}D_{i4}-D_{03}D_{k4}\ge0 .
}
This follows by clearing denominators. If an extreme pair has zero sum, both products are zero. Add the ordering inequalities and the established bounds on the largest mean in each column.\par
Number the six ratios from 0 to 5 in pair order \((0,1),(0,2),(1,2)\), with column 3 before column 4 in each pair. A ratio split compares \(d\) with \(j/40\) for an integer \(j\) from 0 to 40. On the high side \((40-j)y-(40+j)x\ge0\), on the low side the opposite sign holds. The branch condition is on the ratio itself. The linear inequality is only a consequence, a distinction relevant at \(x=y=0\).\par
For ordered lengths \(x\le y\le z\) in one column, let \(u\),\(v\) be the adjacent ratios and \(w\) the extreme ratio. Then\par
\showeq{
w=(u+v)/(1+uv),\qquad u=(w-v)/(1-wv)\quad(v<1).
}
If \(x=y=0<z\) the ratios are \(0,1,1\), and for three zero lengths they all vanish. If \(x=0<y\) then \(u=w=1\). These cases also satisfy the first identity. It is nondecreasing in each argument. The inverse expression is nondecreasing in \(w\) and nonincreasing in \(v\). The routine \texttt{tighten} uses these identities with outward rounding to integer fortieths. It also uses the comparison of the column maxima. Each tightening retains every feasible configuration.\par
For each pair the routine \texttt{inner\_lines} selects zero and at most two other shifts from interval midpoints rounded to multiples of 0.05. We only need validity of the selected shifts. For each fixed division point the supports in (10) can be selected independently. Which families are used depends on the interval, with the additional family 33 available in some leaves. Each inequality is justified by Sections 5--7. The tree can also split individual distances in thousandths. Both children of every node are included, with the boundary admitted on both sides. Every feasible list reaches at least one tested leaf.\par
\sect{Integer combinations}
Use homogeneous variables \(x_0=1,\ x_1,\ldots,x_{15}\) for the lexicographically ordered pairs of \(0,1,2,3,4,h\) and \(x_{16}=z\). All coordinates are in the unit interval. Put \(O=8S-81x_0\). Under strict excess \(O\) itself is an allowed nonnegative linear form. The certificate uses the following rows.\par
\begin{center}\small\begin{tabular}{@{}lp{.77\linewidth}@{}}\toprule
{Tag} & {Nonnegative polynomial}\\
\midrule
{p} & {Product of two linear bounds, including mass bounds}\\
{v} & {Mass inequality (11)}\\
{s} & {Square of a linear form}\\
{q} & {Ptolemy, potential, (12), or the column comparison}\\
{d} & {Double application of (1)}\\
{j, o} & {Common division point estimates from Section 8}\\
\bottomrule\end{tabular}\end{center}
At each leaf use \(N=10^{36}\) and the supplied positive integer multipliers \(k_i\) to form\par
\showeq{
P=N O x_0+8\sum_i k_i P_i
=\sum_{0\le i\le j\le16}c_{ij}x_ix_j.
}
All coefficients, including the mixed ones, are accumulated exactly. Check that\par
\showeq{
c_{00}+\sum_{(i,j)\ne(0,0)}\max(0,c_{ij})<0 . \qquad (\mathrm{20})
}
This is an upper bound for \(P\) on the unit cube with \(x_0=1\). Yet \(P\ge NO>0\) in the proposed counterexample. The negative residual depends on the scaling of the combination. It is not a gap estimate in the original problem.\par
\textbf{Results for the main tree.}\par
\begin{center}\small\begin{tabular}{@{}lrrr@{}}\toprule
{Stage} & {Leaves} & {Multipliers} & {Maximum depth}\\
\midrule
{(18)} & {1} & {153} & {0}\\
{Outer} & {120} & {17 922} & {9}\\
{Inner} & {1 202} & {170 572} & {20}\\
\bottomrule\end{tabular}\end{center}
The test (20) succeeds throughout. Hence \(S\le81/8\), and \(S-z\le81/8\) because \(z\ge0\). Together with Section 1 this proves Theorem~1. \hfill\rule{5pt}{5pt}\par

\sect{The formal proof and its verification}
The accompanying software~\cite{artifact} gives two ways to inspect the finite argument. The Lean proof also connects the argument to tensor rank over a field. We describe these separately, since checking an integer combination alone cannot establish that the inequalities entering it hold for spectral distances.

\parthead{Closing the tensor-theoretic inputs}
The entry point is \texttt{Inputs.lean}. For an arbitrary type \(k\) equipped with a field structure, \texttt{G7.solution} gives the two exponents, \texttt{G7.catalog} pairs them with their graph6 strings and \texttt{G7.rank\_limit} states convergence of the normalized ordinary ranks. The identification of the census numbers with the strings uses the external data in~\cite{census}. The mathematical statements can be read using only the two edge sets.

The intermediate theorem \texttt{both\_graphs} in \texttt{G7/ClosedResults.lean} is parametric in the spectral model, a complete-graph bound and the rectangular lower bound. We discharge those parameters as follows.
\begin{enumerate}
\item \emph{Local prices and limits.} Grouping tensor legs at coincident sites requires care with empty fibers. For a finite placement of positive diameter, let \(w(T)\) be the spectral value after grouping, and set \(s=\log_2 w(\Delta(2))>0\). The block and binomial arguments in \texttt{Inputs/Block.lean} and \texttt{Inputs/Binomial.lean} show additivity of \(w^{1/s}\). The loss of at most a factor \(m+1\) on the \(m\)-th power disappears on taking roots. The transfer estimate bounds a change of placement by the sum of the distances moved, weighted by logarithms of the local dimensions. It gives well-defined limiting prices when one changes representatives in a metric ultralimit.
\item \emph{Geometry.} The modules \texttt{Raw}, \texttt{Spectrum} and \texttt{Placement} in \texttt{Inputs} identify the tensor and restriction conventions of Tomar's library with those of the spectral geometry library in~\cite{code}. Geodesic extension, CAT(0) comparison and the Gaussian normalization on flat charts are then transferred to the model of Section 1. In particular \texttt{G7/Realize.lean} supplies a whole closed convex region of admissible lists. This justifies adding the moving minimizers to the configuration.
\item \emph{Matrix and clique tensors.} The rectangular bridge matches the coefficients and rank decompositions in both directions at each power. The three index sets of dimensions \(d^m\) are identified with \(m\)-tuples of \(d\)-valued labels. The modules \texttt{MatrixEquality} and \texttt{Formula} then transfer the limit and the formula from~\cite{rectangle,code}. For the complete graph, \texttt{CliqueRank} translates the arbitrary-field bound of~\cite{khor} directly. This step also covers finite fields. The mass inequality follows in \texttt{Mass}.
\end{enumerate}
The theorem \texttt{G7.external\_inputs} collects these results. The use of borrowed libraries, including changes to imports and proofs, is recorded in \texttt{vendor/README.md}, \texttt{vendor/OAI/CHANGES.md} and \texttt{reports/vendor.tsv}.

\parthead{From continuous inequalities to finite checks}
Within the \texttt{G7} directory, the modules \texttt{Flat}, \texttt{Extension}, \texttt{Comparison} and \texttt{PriceBridge} treat the flat patch. The chord estimate uses \texttt{Width}, \texttt{Cross}, \texttt{Project} and \texttt{Ellipse}. The formal route through projection and Gaussian moments differs in detail from the planar comparison in Section 3. The modules \texttt{Direction}, \texttt{Advance} and \texttt{Barrier} treat simultaneous activity, first variation and the comparison of Section 4.

\begin{center}\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Family & Rectangles & Steps & Assembly module\\
\midrule
2  &629&4\,475&\texttt{G7.F2.All}\\
5  &749&4\,851&\texttt{G7.F5.All}\\
27 &307&950&\texttt{G7.F27.All}\\
28 &1\,242&13\,506&\texttt{G7.F28.All}\\
31 &1\,167&9\,416&\texttt{G7.F31.All}\\
33 &197&567&\texttt{G7.F33.All}\\
X8 &3\,252&50\,643&\texttt{G7.F8.All}\\
\midrule
Total &7\,543&84\,408&\\
\bottomrule
\end{tabular}
\end{center}
Each assembly proves both children of every split up to the root rectangle. Zero steps suffice if the initial state already passes the terminal tests. The modules \texttt{ExactGrid}, \texttt{ExactPath}, \texttt{ExactTable} and \texttt{ExactX} connect these checks to real inequalities. For the other tree the six orders of the second column have \(92,61,196,207,146,500\) leaves. The proofs in \texttt{Outcome} and \texttt{Complete} account respectively for 73 and 1\,129 of them. As an example, in \texttt{Inner/Leaf1\_54.lean} one can follow the interval bounds through the permitted supports to the integer rows. Each row is checked up to positive scaling and each product is justified before the sign test (20) is applied. Across all three stages there are 188\,647 multipliers.

\parthead{Reproduction and scope}
The software includes a pinned Lean 4.35.0 project~\cite{lean,mathlib}, build scripts, the list of proof targets, and a driver for replay into an initially empty kernel environment. In the archived run the driver compared all 262\,778 declarations in the dependency closure of ten targets, including the final rank limit. The reported axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Replay uses the Lean kernel on compiled declarations. It shares the kernel implementation with the build. The archived logs document that run. Rebuilding the source and performing a fresh replay are separate reproducibility checks.

For a shorter arithmetic check, extract the companion certificate archive and run \texttt{python -I -S check.py}. The script uses rational and integer arithmetic on the supplied witnesses. It does not call an optimizer. The script \texttt{audit\_paths.py} recomputes the polynomial controls by interpolation. These programs allow inspection of the finite part without compiling Lean. They share witness data with the construction. The formal theorem does not depend on executing Python or trusting the search that found the witnesses. The English reproduction guide gives complete commands, expected counts and source hashes.

\sect{Consequences for the pole edge}
The equality at the two endpoints gives an interpolation result without an additional certificate.

\noindent\textbf{Corollary 2.} \emph{Give every edge of \(G_-\) wire dimension \(n\ge2\) and add a wire of integer dimension \(1\le d\le n\) between the poles. The asymptotic rank remains \(n^{81/8}\). More generally, if every ordinary edge has \(a\) copies and the pole edge has \(b\) copies, \(0\le b\le a\), all of dimension \(n\), the asymptotic rank is \(n^{81a/8}\).}

\noindent\emph{Proof.} Project the added wire to dimension one for the lower bound. For the upper bound project the pole wire of \(G_+\) to dimension \(d\). In the second assertion group parallel wires and use \(n^a,n^b\) in place of \(n,d\). For \(a=0\) the tensor is simple. \hfill\rule{5pt}{5pt}

\noindent\textbf{Corollary 3.} \emph{There is one spectral point maximizing \(S-(1-w)z\) for every \(0\le w\le1\), and the maximum is \(81/8\). Every maximizer for \(w<1\) identifies the poles in the metric quotient.}

\noindent\emph{Proof.} By duality a maximizer for \(G_-\) exists. At this point \(81/8=S-z\le S\le81/8\), so \(z=0\). For any spectral point,
\[
 \frac{81}{8}-\bigl(S-(1-w)z\bigr)\ge(1-w)z .
\]
This proves both statements. \hfill\rule{5pt}{5pt}

The proof depends on two centers sharing one physical division point. The principle in Sections 2--5 applies to other configurations, but the numerical supports and the covering trees here are specific to these graphs. Extending the method to an arbitrary number of centers would require control of the simultaneous orientation and a replacement for the finite elimination in Sections 10--12.

\parthead{Contributions and use of AI}
Klim Rumiantsev selected the problem, coordinated the research, directed successive choices of proof strategy and requested critical checks, formalization and kernel replay. OpenAI Codex was used extensively to develop the mathematical argument, search for and check certificates, implement the Lean formalization, run verification, examine prior work and draft the English manuscript. This disclosure does not assert independent human verification of every argument or line of code. The formal statements and the proof sources are provided for review.

\noindent\textbf{Availability.} Article DOI \href{https://doi.org/10.5281/zenodo.25457531}{10.5281/zenodo.25457531}. The proof package~\cite{artifact} includes the formalization, rational witnesses, checkers and verification reports. Its original software is distributed under Apache-2.0. Third-party components retain their notices and licenses. The article is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}